\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Kloosterman fractions with shifted weights and products of two primes},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}

\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\F}{\mathbb F}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{\detokenize{#1}}}}
\newcommand{\abs}[1]{\left|#1\right|}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\E}{\mathbb E}
\newcommand{\ov}{\overline}
\newcommand{\vp}{\varphi}

\newcommand{\cI}{\mathcal I}
\newcommand{\cC}{\mathcal C}

\newcommand{\e}{\mathrm e}

\newcommand{\cond}{\operatorname{cond}}
\newcommand{\ia}[2]{\langle #1,#2\rangle}
\newcommand{\ls}{\mathrel{\ll_*}}
\newcommand{\bbP}{\mathbb P}

\makeatletter
\renewcommand*\l@section{\vskip2.8pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\newcommand{\cG}{\mathcal G}

\newcommand{\rad}{\operatorname{rad}}

\begin{document}
\begin{center}
{\LARGE\bfseries Kloosterman fractions with shifted weights\\[3pt]
and products of two primes\par}
\vspace{11pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Fix $0<\rho<1$. For every sufficiently small fixed $\beta>0$
we prove a level of distribution of $1/2+\rho\beta$ for
products of two primes of sizes $X^{1/2-\beta}$ and
$X^{1/2+\beta}$. We sum over all moduli up to this level,
taking the maximum over reduced classes for each modulus.
The estimate saves any power of the logarithm even with
the absolute value inside the sum over the shorter prime.
In this form $\rho=1$ is impossible by integrality.
For general bilinear sums we allow arbitrary concentration
of either sequence subject to a second moment bound, with
a restriction on the maximum of the other sequence.

The general estimate concerns a sequence on an interval of
length $N$ sampled on progressions $a_q/m\bmod q$, for
$q\asymp Q$ and $m\asymp M$. Write $J=N/Q$ and $H=Q/M$.
For each fixed integer $s\ge2$ we obtain a power saving
after removing small conductors when $J\ge1$,
$J^{s(36\cdot4^s+528)}\le Q$ and $1\le H\le J^s N^{-\eta}$
with $\eta>0$ fixed and coefficients bounded by one.
For arbitrary complex coefficients we isolate the diagonal
term in the sampled second moment. We study an eigenvector of the
difference of two quadratic forms. An estimate for
Kloosterman fractions with variable numerators and a
weight shifted by the modulus removes all terms with a
singleton index in its $2s$-th moment, up to a power saving.
\end{abstract}
\tableofcontents
\clearpage
\section{How far can the modulus approach the longer factor?}
\label{sec:question}

Let $p$ and $\ell$ be primes in $(M,2M]$ and $(N,2N]$,
where $MN=X$ and $M<\sqrt X<N$. To count the products
$p\ell$ in a reduced class $a\bmod q$, one may fix $p$
coprime to $q$ and count the longer prime in the progression
$a/p\bmod q$. If $M<q$, even using every integer in
$(M,2M]$ selects only part of the row of residue classes.
The selection can change with $q$. How large can $q$ be if
we want a small error on average and allow no cancellation
between the errors at different $p$?

Write $k\sim K$ for $K<k\le2K$, $\pi(I)$ for the number of
primes in an interval $I$ and $\pi(I;q,y)$ for the number
in $y\bmod q$. A star on a maximum restricts the variable
to units. Division in a residue class uses modular inversion.

\begin{thm}\label{th:primes}
Let $X$ tend to infinity and set
\[
    M=X^{1/2-\beta},\qquad N=X^{1/2+\beta}.
\]
Fix an integer $s\ge2$ and real numbers $\theta,\beta$ with
\begin{equation}\label{eq:range}
 0<(s+1)\theta<(s-1)\beta,\qquad
 C_s\beta+(C_s-s)\theta<s/2,\qquad C_s=s(36\cdot4^s+528).
\end{equation}
For every $B>0$ we have
\begin{equation}\label{eq:prime}
 \sum_{q\le X^{1/2+\theta}}\max_{a\bmod q}^*
   \sum_{\substack{m\sim M\\(m,q)=1}}\ \sup_{I\subset (N,2N]}
      \abs{\pi(I;q,a/m)-\frac{\pi(I)}{\vp(q)}}
               \ll_{s,\beta,\theta,B} \frac{X}{(\log X)^B},
\end{equation}
where $I$ runs over intervals.
\end{thm}

In particular we can take $\theta=\rho\beta$ for any
fixed $0<\rho<1$ and all sufficiently small fixed $\beta>0$.
Choose $s>(1+\rho)/(1-\rho)$ and then take
\[
      0<\beta<\frac{s}{2(C_s+(C_s-s)\rho)}.
\]
For $\rho=9/10$ one may take $s=20$ and $\beta=10^{-15}$.
The level in this example is very close to $1/2$. The
point of varying $s$ is the proportion of the distance
to $1/2+\beta$ which the level can cover. We do not let
$s$ grow with $X$.

To recover the product count, keep only primes $m=p$ and
take $I=(N,2N]\cap(0,x/p]$. We may take the maximum in
$x$ as well as in $a$. The main term is $1/\vp(q)$ times
the number of prime pairs in the box with $p\ell\le x$
and $(p\ell,q)=1$, since $q<N$ for large $X$. The estimate
also holds if the set of short primes is restricted in
any way depending on $q$ and $a$.

\subsect{The endpoint}
For $0<\beta<1/2$ fixed, \eqref{eq:prime} fails at
$\theta=\beta$, even for $m$ prime and $I=(N,2N]$ fixed.
For $N/2<q<N$ the prime number theorem and
$q/\vp(q)\ll\log\log q$ give
\[
     \frac{1}{\log N}\ll \frac{\pi(I)}{\vp(q)}
                  \ll\frac{\log\log N}{\log N}<\frac12
\]
for large $N$. The distance to the nearest integer is then
the mean itself. There are $\gg M/\log M$ primes
$m\sim M$ coprime to each such $q$, so the left side
restricted to these primes is $\gg X/(\log X)^2$.
This argument uses the order of the absolute value and
the sum over $m$. The distribution of the signed sum
with both factors of order $\sqrt X$ for general classes
above $\sqrt X$ remains a separate problem.

\subsect{Sampling an arbitrary sequence}
For $D\ge1$ put
\[
 \Delta_{q,D}(l;a)=\ind_{l\equiv a\bmod q}-
    \frac1{\vp(q)}\sum_{\substack{\chi\bmod q\\ \cond(\chi)\le D}}
                                  \chi(l)\ov{\chi(a)} .
\]
Here $a$ is a unit. Dirichlet characters are extended
by zero off the units and $\cond$ is the conductor.
In particular $\Delta_{q,D}$ vanishes on nonunits.
For real $M,N,Q\ge1$ write
\[
      J=N/Q,\qquad H=Q/M,\qquad L=(H/J^s)^{1/(2s-2)}.
\]

\begin{thm}\label{th:general}
Fix an integer $s\ge2$. Suppose $N\ge2$ and
\begin{equation}\label{eq:sizes}
       1\le J,\qquad J^{C_s}\le Q,\qquad 1\le H\le J^s .
\end{equation}
Let $\cI$ be an interval of length $N$, open on the left
and closed on the right, contained in $(N',2N']$ with
$N\le N'\le N J^{s-1}$. For any complex sequence $A$ on
$\cI$ with $|A|\le1$ and every $\eps>0$ we have
\begin{equation}\label{eq:general}
 \frac1{QM}\sum_{q\sim Q}\max_{a\bmod q}^*
  \sum_{m\sim M}\sup_{I\subset\cI}
   \abs{\frac1J\sum_{n\in I} A(n)\Delta_{q,J}(mn;a)}^2
            \ll_{s,\eps} Q^\eps L.
\end{equation}
The supremum is over intervals. The sequence $A$ is
common to all the choices in this formula.
\end{thm}

The range $Q>\sqrt{MN}$ corresponds to $H>J$. In
\eqref{eq:general} the saving is a power whenever
$H/J^s\le N^{-\eta}$ for fixed $\eta>0$. For sequences with large individual values the
following formula identifies the contribution of
repeated use of the same integer.

\begin{thm}\label{th:diag}
Under the length conditions of Theorem~\ref{th:general},
let $a_q$ be any choice of units, and let $f$ be
any complex sequence on $\cI$. Write
$\|f\|_2^2=N^{-1}\sum_{n\in\cI}|f(n)|^2$. Then
\begin{align}
 &\frac{1}{QM}\sum_{q\sim Q}\sum_{m\sim M}
   \abs{\frac1J\sum_{n\in\cI} f(n)\Delta_{q,J}(mn;a_q)}^2
                                                     \notag\\
 &\qquad=\frac{1}{QM J^2}\sum_{q\sim Q}\sum_{m\sim M}
    \sum_{\substack{n\in\cI\\ mn\equiv a_q\bmod q}} |f(n)|^2
                 +O_{s,\eps}\big(Q^\eps L\|f\|_2^2\big).
                                                     \label{eq:diagonal}
\end{align}
\end{thm}

For $|f|\le1$ the displayed diagonal is $O(1/J)$,
which is within the error scale for $\|f\|_2\asymp1$.
For a sequence concentrated at an integer selected
on many rows it can be much larger than $L\|f\|_2^2$.
The identity concerns the full interval. We insert
independent cutoffs only for the upper bound
\eqref{eq:general}.

\subsect{Concentration on one side}
Let $\tau$ count divisors. We say a family of complex
sequences $b$ on $(Y,2Y]$ satisfies the Siegel--Walfisz
condition if there is a fixed $K_1\ge0$ such that
for all $B,C>0$ and all nonprincipal primitive characters
$\chi^*$ of conductor at most $(\log Y)^C$ we have
\begin{equation}\label{eq:sw}
  \sup_{I\subset(Y,2Y]}\abs{\sum_{\substack{l\in I\\(l,r)=1}}
                        b(l)\chi^*(l)}
      \ll_{B,C} Y(\log Y)^{-B}\tau(r)^{K_1}\qquad(1\le r\le Y^2).
\end{equation}
The constants must be uniform in the family.

\begin{cor}\label{cor:bilinear}
Take $M,N,\beta,\theta$ as in Theorem~\ref{th:primes}.
There is $c=c(s,\beta,\theta)>0$ with the following
property. For $K\ge0$ suppose
\begin{align}
  &\frac1N\sum_{n\sim N}|A(n)|^2,\quad
    \max_{q,a}\frac1M\sum_{m\sim M}|\xi_{q,a}(m)|^2
                                    \ \le(\log X)^K,       \notag\\
  &\min\left(\|A\|_\infty,\ \max_{q,a}\|\xi_{q,a}\|_\infty\right)
                                      \le X^c .            \label{eq:div}
\end{align}
Here $q\le X^{1/2+\theta}$ and $a$ runs over the units
modulo $q$. For every $B>0$ there is $C=C(B,K)>0$
such that with $D=(\log N)^C$ we have
\begin{equation}\label{eq:bilinear}
 \sum_{q\le X^{1/2+\theta}}\max_{a\bmod q}^*
  \sum_{m\sim M}|\xi_{q,a}(m)|\sup_{I\subset(N,2N]}
    \abs{\sum_{n\in I} A(n)\Delta_{q,D}(mn;a)}
                   \ll\frac{X}{(\log X)^B}.
\end{equation}
If $A$ satisfies \eqref{eq:sw} we may take $D=1$.
\end{cor}

Taking $A$ to be the indicator of the primes yields
Theorem~\ref{th:primes} by the Siegel--Walfisz theorem.
This application is ineffective. The bound in
Theorem~\ref{th:general} uses no input about zeros of
Dirichlet $L$-functions.

Some restriction on concentration is necessary. Take
primes $m_0\sim M$, $n_0\sim N$ and weights supported
on these single points with respective values $\sqrt M$
and $\sqrt N$. Both satisfy \eqref{eq:sw}. For
$X^{1/2+\theta}/2<q\le X^{1/2+\theta}$ coprime to
$m_0n_0$, take $a=m_0n_0\bmod q$. The correction from
$O(D^2)$ characters is $o(1)$ in the kernel. Thus these
moduli alone contribute $\gg X^{1+\theta}$.

\subsect{A square after the sum over moduli}
There is a second way to remove the characters of
small conductor, using only the short sequence.

\begin{cor}\label{cor:dual}
Take the same parameters and $c$ as in
Corollary~\ref{cor:bilinear}. For each $q\le X^{1/2+\theta}$
choose a unit $a_q$, an interval $I_q\subset(M,2M]$,
a real endpoint $t_q$, and $|\gamma_q|\le1$.
Let $w_q$ satisfy \eqref{eq:sw} on $(M,2M]$,
$\sum_{m\sim M}|w_q(m)|^2\le M(\log X)^K$ and
$\|w_q\|_\infty\le X^c$. Set
\[
  B(n)=\sum_{q\le X^{1/2+\theta}}\gamma_q
       \sum_{\substack{m\in I_q\\mn\le t_q}}w_q(m)\Delta_{q,1}(mn;a_q).
\]
Then for every $A_0>0$,
\begin{equation}\label{eq:dual}
   \sum_{n\sim N}|B(n)|^2\ll NM^2(\log X)^{-A_0}.
\end{equation}
The same bound holds for
$\sum_{p\sim N,\ p\ {\rm prime}}(\log p)|B(p)|^2$.
\end{cor}

In the two corollaries the implied constants may
depend on $s,\beta,\theta,K$, the requested saving
and the data of \eqref{eq:sw} when used.
Examples of $w_q$ are the primes and the integers
with no prime divisor at most
$y=\exp(\log X/(\log\log X)^2)$, each with weight one.
The latter example concerns the question in
\cite[Section~9]{CosmosEH}. We give the precise
comparison in Section~\ref{sec:dual}.

\section{Comparison with earlier estimates}\label{sec:context}

\subsect{Two and three parts}
The statements closest to Theorems~\ref{th:primes}
and~\ref{th:general} are \cite[Theorems~1.1 and~1.2]{Pouly2026Sampling}.
In that paper we partition the support into two or three
sets and compare the sums on each set to the original
sum. In the notation of \eqref{eq:general} the earlier
pairs of exponents were
\[
  \begin{array}{c|c|c|c}
     s & \text{condition} & \text{mean square up to } Q^\eps
            & \text{upper limit on }\theta/\beta\\ \hline
     2 & J^{224}\le Q   & (H/J^2)^{1/3} & 1/3\\
     3 & J^{1472}\le Q  & (H/J^3)^{1/7} & 1/2
  \end{array}
\]
with $N'\le NJ^2$ in both lines. The present bound gives
exponents $1/2$ and $1/4$ in the two mean squares under
more restrictive size conditions and allows all fixed
$s$. The earlier estimates still give larger absolute
levels in parts of their range. In particular
\cite[Theorem~1.1]{Pouly2026Sampling} gives
$\theta=1/900$ at $\beta=1/299$.
The new range includes $\theta/\beta>1/2$.
For example one may take $s=4$, $\beta=10^{-5}$ and
$\theta=1/180000$.

Our use of the additive large sieve, the passage to small
conductors and the passage to all smaller moduli follow
\cite{Pouly2026Sampling}. We give the arguments, including
the changes in the length conditions, below. The new
part concerns a single sequence, an eigenvector on a set
of typical integers. We need a comparison of two
quadratic forms with only one input known to be an
average of products of shifts.

\subsect{The choice of class and of weights}
For a common integer $a$, Fouvry and Radziwi\l\l{}
\cite[Theorem~1]{FRbalance} use dispersion to treat two
real divisor-bounded sequences, with their Siegel--Walfisz
hypothesis on the longer one. In the present notation
their dyadic range is
\[
       N^{56/23}X^{-17/23+\eps}\le Q\le NX^{-\eps}.
\]
Wright \cite[Theorem~2.2]{WrightII} gives the lower
endpoint $N^{34} X^{-17+\eps}$ with the same upper
restriction. These results allow $1\le |a|\le X$,
fixed throughout the sum over moduli. For $\beta$ small
they already approach the exponent of $N$ in this problem.
For another range up to $NX^{-\sigma}$ with a common
class, see Arzeno \cite[Theorem~1.7]{Arzeno}.
Here each modulus has its own class and its own short
coefficients. The absolute value in \eqref{eq:prime}
even permits a sign chosen after counting the long primes
for each short factor.

For products of two primes Rakhmonov
\cite[Theorem~1]{RakhmonovProducts} uses a given large
even integer on the right of the congruence and
squarefree moduli $qr$ with separate weights on the
two factors. The level reaches $6/11-\eps$ at short
prime exponent $5/11$. Li \cite[Theorem~1.3]{LiMulti}
treats a bilinear sum close to equal lengths with a
fixed class and separate weights on the two factors
of the modulus, imposing a lower bound on the least
prime factor on one side of the convolution.
For the corresponding distinction
between conditions on moduli and conditions on classes
for individual primes, see Maynard
\cite[Theorems~1.1 and~1.2]{May}. Our sum includes
prime moduli and makes no demand on the prime factors
of any modulus.

When the short weight is one over an interval,
\cite[Theorem~1.1]{Pouly2026NumeratorsVtwo} allows both
variables to have size $\sqrt X$ for arbitrary classes
up to $X^{35/69-\eps}$. The extension to more general
weights there depends on their cost in additive Fourier
inversion. For classes given by small rational numbers,
\cite[Theorem~1.1]{Pouly2026Powers} allows two arbitrary
sequences with second norm bounds and goes beyond
equal lengths by a subpolynomial factor in the modulus,
after removing small conductors. The same restriction
on classes with a power bound on the height occurs in
\cite[Theorem~1.2]{Pouly2026Column}, which treats one
variable with a convolution structure. Neither this latter
class restriction nor a convolution hypothesis is used
in Theorem~\ref{th:general}. Theorem~\ref{th:primes}
concerns products and leaves open the maximal
distribution problem for individual primes of size $X$
in the Elliott--Halberstam conjecture \cite{EH}.

\subsect{Fractions}
We use the amplification of Duke, Friedlander and
Iwaniec \cite{DFIfr}. For the trilinear problem with a
further variable in the numerator see Bettin and
Chandee \cite{BCfractions}. At comparable lengths
recent estimates of Dong, Robles and Zeindler
\cite[Theorem~1.1]{DRZ} and Pascadi
\cite[Theorems~1.1 and~1.2]{PascadiFractions}
treat a common numerator or a further sum with a
separate coefficient on the numerator. In our problem
the numerator may depend on the denominator.
A maximum over numerators
chosen separately for each denominator is treated in
\cite[Theorem~2.1]{Pouly2026NumeratorsVtwo}. The
fourth moment there permits the second list of
numerators arising from amplification to disappear before
completion. Here we retain two weights, one at the
integer being inverted and one at its translate by a
multiple of the modulus. The latter gives eight groups
of shifted functions in the fourth moment. We use a
uniformity estimate for the reciprocal phase to handle
all eight at once.

\section{A moment with one distinguished index}\label{sec:idea}

We explain the argument first for a row of progression
sums
\[
        U_q f(y)=\frac1J\sum_{\substack{n\in\cI\\n\equiv y\bmod q}} f(n).
\]
Throughout the paper functions on $\cI$ are extended by
zero. Give each entry in the array of rows $q\sim Q$
mass $1/Q^2$. Fix the classes $a_q$ and give the entries
$y=a_q/m$, $m\sim M$ coprime to $q$, mass $H/Q^2$ instead,
discarding the others. We call this the sample.
The loss in bounding a positive sum on the sample by one
on the full array can be as large as $H$.

\subsect{What to expect in a fourth moment}
For independent real signs on the integers, the sum on a
row entry containing $l$ integers has fourth moment
$3l^2-2l$ before division by $J^4$. Only index lists
with two pairs or one repeated index contribute. Thus
the expected fourth moment on the full array is
$O(J^{-2})$. Even if we choose the sample after seeing
the signs we obtain $O(\sqrt H/J)$ for the expected
sampled second moment by Cauchy's inequality.

For an arbitrary sequence, four distinct integers in
one progression may give a large contribution. The
idea is to test the change of measure on an eigenvector
$h$ of the difference of the two second moment forms,
with a correction for the units in the full rows.
Consider the contribution of the four distinct integers
to the full fourth moment of $Uh$. If the first is $n$,
the others have the form $n+c_i q$ with $c_i\ne0$.
Summing in $q$ first leaves an inner product of $h$
with an average of three shifted functions. If the
eigenvalue is large we can replace $h$ in this inner
product by the difference of the two forms applied to
$h$, divided by the eigenvalue. The gain comes from
testing that difference against the average of shifts.
The same reasoning applies to a single index occurring
just once in any even moment. The other indices can
have arbitrary multiplicities.

\subsect{The required cancellation}
Write $\e(t)=\exp(2\pi i t)$, $\e_q(t)=\e(t/q)$.
Fourier expansion of the selecting interval in the
variable $m$ produces the phase $\e_q(b_q/n)$, where
the numerator can change freely with $q$. On opening
two sums on the same row, if $n$ is in the first
then the variable in the second is $n+kq$. The
following result retains the average of shifts there.

In estimates from here on $A\ls B$ means
$|A|\ll_\eps Q^\eps B$ for every $\eps>0$, with
dependence allowed also on fixed integer parameters
such as $s$ or $d$. We combine only a bounded number
of such losses. On $\cI$ use
\[
     \E_{\cI} f=\frac1N\sum_{n\in\cI} f(n),\qquad
     \|f\|_p=(\E_{\cI}|f|^p)^{1/p}\quad(1\le p<\infty)
\]
and the supremum norm for $p=\infty$.

\begin{thm}\label{th:shift}
Fix $d\ge3$ and put
\[
     \gamma=2^{-d},\qquad Z=Q^{\gamma/(9+66\gamma)}.
\]
Suppose $Q\ge2$, $1\le J=N/Q\le Z^{1/16}$ and
$\cI$ is an interval of length $N$ in $(N',2N']$
with $N\le N'\le Q\sqrt Z$. Let
\begin{equation}\label{eq:block}
 D(m)=\ind_{m\in\cI}\e(\xi m)\frac1Q
         \sum_{l\sim Q}\prod_{i=1}^{d'} B_i(m+c_i l),
 \qquad 0\le d'\le d ,
\end{equation}
where $\xi\in\R$, each $c_i$ is an integer with
$1\le |c_i|\le 4J$, and $|B_i|\le1$ on $\Z$.
For any integer $|k|\le 3J$, any complex sequence $f$
on $\cI$, any $|\alpha_q|\le1$ and any integers
$b_q$ with $(b_q,q)\le Z$,
\begin{equation}\label{eq:shift}
 \frac1{QN}\abs{\sum_{q\sim Q}\alpha_q
    \sum_{\substack{n\in\cI\\(n,q)=1}}
      f(n)D(n+kq)\e_q(b_q/n)}
                  \ls \sqrt{N'/N}\,Z^{-1/2}\|f\|_2.
\end{equation}
\end{thm}

All the data in $D$ are common to the moduli. Repeated
$c_i$ are allowed. The empty product is one, so the case
$d'=0$, $\xi=0$ gives the interval indicator times a
constant $\asymp1$. The proof occupies
Sections~\ref{sec:phase} and~\ref{sec:shift}.
We then specify the operator and its domain, compare
the measures, and carry out the moment argument in
Sections~\ref{sec:array}--\ref{sec:moment}.

\section{A reciprocal phase and several averages}\label{sec:phase}

We will sum in an interval of a variable $b$ with a
phase of modulus $a\le2Q$. The shifts in the weights
will be rational affine functions of $b$. We use an
auxiliary prime field, so the slopes need only stay
nonzero in that field.

Take a prime $p_0$ between $100(d+1)N$ and $200(d+1)N$,
where $N=QJ$ as in Theorem~\ref{th:shift}.
Use probability averages on $G=\F_{p_0}$ and its powers.
Let $\cC$ be complex conjugation. For a function $K$ on
$G$ define its Gowers norm by
\begin{align}
  \|K\|_{U^d}^{2^d}
   &=\E_{b,\mathbf u\in G\times G^d}
       \prod_{\omega\in\{0,1\}^d}
         \cC^{|\omega|}K(b+\omega\cdot\mathbf u) \notag\\
   &=\E_{\mathbf v\in G^{d-1}}
       \abs{\E_{b\in G}
        \prod_{\omega\in\{0,1\}^{d-1}}
            \cC^{|\omega|}K(b+\omega\cdot\mathbf v)}^2 .       \label{eq:cube}
\end{align}
The second line averages over the last step and the
base point together.

\begin{lem}\label{lem:phase}
Let $1\le a\le2Q$ be an integer, $c\in\Z$, $I\subset[1,2Q]$
an interval, and $\xi\in\R$. Take an integer $1\le R\le Q$
with $(R,a)=1$ and any class $b_0\bmod R$. Put
\[
  K(b)=\ind_{\substack{b\in I\\ b\equiv b_0\bmod R}}\ind_{(b,a)=1}\e_a(c/b)\e(\xi b),
        \qquad D_1=\prod_{\substack{p\parallel a\\p\nmid c}}p
\]
using the representative in $I$ if it exists and taking
zero outside the indicated support. Then
\[
                  \|K\|_{U^d}\ls
                (RJ)^{-(d-1)\gamma}J^{-2\gamma}
                 (R/D_1)^\gamma.
\]
\end{lem}

For a reciprocal phase over a prime field see
Fouvry, Kowalski and Michel
\cite[Theorem~1.1, function $\varphi_2$]{FKMGowers}.
We use the interval calculation of
\cite[Section~5]{Pouly2026Sampling} for a general fixed $d$.

\begin{proof}
If all interval conditions in \eqref{eq:cube} hold,
each step $v_i$ lifts to an integer of absolute value
at most $2Q$, divisible by $R$. These lifts, added to $b\in I$, give the
integer vertices without wraparound by the choice of
$p_0$. The constraints leave an interval in the progression
$b\equiv b_0\bmod R$. The real linear phases cancel.

For fixed lifted steps let $g$ be the product of those
$p\mid D_1$ at which two distinct shifts
$\omega\cdot\mathbf v$ agree modulo $p$. Complete the
remaining periodic function of $b$ modulo $a$.
For any Fourier coefficient and any $p\mid D_1/g$,
the Chinese remainder theorem gives a local sum with
phase
\[
   \eta_p\sum_{\omega\in\{0,1\}^{d-1}}
       \frac{(-1)^{|\omega|}}{b+\omega\cdot\mathbf v}
                 +t_p b,\qquad \eta_p\in\F_p^\times .
\]
The finite poles are excluded from the sum and are all
simple. This rules out the form $U^p-U+\mathrm{constant}$
over the algebraic closure, since a pole of that expression
would have order divisible by $p$. The Weil bound for
rational functions gives $O_d(\sqrt p)$ for this factor
\cite[Lemma~7]{DM}. There are $2^{d-1}$ finite poles
and at most a simple pole at infinity.

With the trivial bounds at other prime powers the
complete sums are $\ls a\sqrt{g/D_1}$. Here a fixed
constant to the power of the number of prime divisors
of $a$ is $\ls1$. Writing $b=b_0+Rl$ before completion
simply permutes the complete Fourier coefficients up
to unit factors since $(R,a)=1$. Whole periods and
Fourier completion of one partial period cost
$O(Q/(Ra)+\log(2a))$ by the geometric sum bound.
After division by $p_0$ the inner average in
\eqref{eq:cube} is $\ls J^{-1}\sqrt{g/D_1}$.

We need the mass of collisions with the shorter range
of steps. Write $v_i=R u_i$ and put $Y=Q/R\ge1$.
For $\ell\mid D_1$, each $p\mid\ell$ has at most
$C_d=\binom{2^{d-1}}2$ possible collision equations in
the $u_i$ as $p\nmid R$. Fix one for each prime.
Assign the prime to the last variable in its equation
with a nonzero coefficient, necessarily $\pm1$.
Let $\ell_i$ be the product assigned to $u_i$.
By the Chinese remainder theorem, once the preceding
variables are chosen, $u_i$ is in one class modulo
$\ell_i$. Thus the number of tuples with $|u_i|\le2Y$
is
\[
  \ll_d \prod_{i=1}^{d-1}(1+Y/\ell_i)
       \ll_d \frac{Y^{d-1}}{\ell}\, R .
\]
For the last inequality, among the factors
$\max(1,\ell_i/Y)$ either all are one or their product
is at most $\ell/Y\le 2R$. This accounts for a large
divisor even when the box is shorter than that divisor.

Use $g\le\sum_{\ell\mid g}\ell$ on the contributing
tuples and zero elsewhere. Since
$\sum_{\ell\mid D_1} C_d^{\omega(\ell)}\ls1$, where
$\omega$ counts distinct prime factors, we obtain
\[
          \E_{\mathbf v}g\ls (RJ)^{-(d-1)} R .
\]
Inserting this into the square in \eqref{eq:cube}
gives the claimed bound.
\end{proof}

\subsect{Removing the shifted factors}
Consider the following average on $G^{1+t}$, $0\le t\le8$,
where $l_j$ are separate variables.
\begin{equation}\label{eq:multi}
 \E_{b,l_1,\ldots,l_t}
 K(b)\prod_{j=1}^t\left(\ind_{l_j\sim Q}
    \prod_{i=1}^{d_j} V_{ji}(\eta_j b+c_{ji}l_j+z_{ji})\right).
\end{equation}
Here $d_j\le d$, $|V_{ji}|\le1$,
$\eta_j,c_{ji}\in G^\times$ and $z_{ji}\in G$.
The indicator uses the image of the integer interval
in $G$. For $K$ as in Lemma~\ref{lem:phase} the modulus
of \eqref{eq:multi} is
\begin{equation}\label{eq:direction}
        \ls J^{-1}R^{-1+3\gamma} D_1^{-\gamma}.
\end{equation}

Indeed an empty group costs at most one by averaging
in $l_j$. For the others expand the indicator in
additive characters, with sum of absolute coefficients
$O(\log(2p_0))$. In a term of this expansion write
\[
 l_j=c_{j1}^{-1}(\eta_j b+c_{j1}l_j+z_{j1})
                 -c_{j1}^{-1}(\eta_j b+z_{j1}).
\]
The first term modifies $V_{j1}$ by a character, the
second modifies $K$ by a character and a constant.
Lemma~\ref{lem:phase} is uniform under this modulation.
This use of the interval saves one differencing step.

At step $i$ translate $b$ by $u$ and each $l_j$ with
$i\le d_j$ by $-\eta_j u/c_{ji}$, leaving the other
variables fixed. Every factor of index $i$ is invariant.
This holds for all its translates from earlier steps.
At the start of step $i$ we may insert the condition
that each of the $i-1$ previous steps has a representative
of absolute value at most $2Q$ divisible by $R$. Indeed
the product of translates of $K$ includes the base
point and its translate by each previous step. The
condition on the steps remains invariant.

Write $X$ for the current variables, $D$ for the
product of the factors being removed, including this
condition, $F$ for the remaining product and $v_i$
for the direction just specified. Previous steps are
included in $X$ and have zero component in $v_i$.
By translation and Cauchy's inequality,
\[
  |\E D F|^2
  \le \E|D|^2\ \E_X\abs{\E_u F(X+uv_i)}^2
   = \E|D|^2\ \E_{X,u} F(X)\ov{F(X+uv_i)} .
\]
The bound for $\E|D|^2$ is $O_d((RJ)^{-(i-1)})$.
After $d$ applications, including the step restriction
even when all groups are exhausted, the remaining
average is the first line of \eqref{eq:cube}.
Taking the successive roots therefore bounds each
modulated average in the expansion of \eqref{eq:multi}
by a constant times
\[
     (RJ)^{-\sum_{i=1}^d(i-1)2^{-i}}\|K\|_{U^d}
          =(RJ)^{-1+(d+1)\gamma}\|K\|_{U^d}.
\]
Summing the Fourier coefficients costs at most
$O((\log(2p_0))^8)$. This is included in $\ls$, so
Lemma~\ref{lem:phase} gives \eqref{eq:direction}.

\section{Amplification with the shifted weight}\label{sec:shift}

We prove Theorem~\ref{th:shift}. We may suppose $Q$ is
sufficiently large in terms of $d$. Put $P=Z^4$.
Write $q_2$ for the product of those $p^j\parallel q$
with $j\ge2$. The proportion of moduli with $q_2>Z$
is $O(Z^{-1/2})$. Every possible $q_2$ has the form
$u^2v^3$, giving $O(\sqrt T)$ possibilities up to $T$,
and we may sum the reciprocals of those greater than
$Z$. Cauchy's inequality on $f$ shows this omission is
admissible. Set $\alpha_q=0$ at the omitted moduli.

\subsect{Grouping products}
For every $n\in\cI$, average its summand over the primes
$u\sim P$ not dividing $n$. There are $\gg P/\log P$
of them by the prime number theorem and the bound
$O(\log n)$ on the number of prime divisors.
Denote the modulus by $s$ for this proof only.
Group the terms by $su\bmod n$ and put
\[
  W=\sum_{n\in\cI}\sum_{x\bmod n}
   \abs{\sum_{\substack{s\sim Q,\ u\sim P\ {\rm prime}\\
         (su,n)=1,\ su\equiv x\bmod n}}
        \alpha_s D(n+ks)\e_s(b_s/n)}^2.
\]
By Cauchy's inequality in $n,x$, the square of the
remaining left side of \eqref{eq:shift} is
\begin{equation}\label{eq:first}
       \ls \frac{N'}N \|f\|_2^2\frac{W}{(QP)^2}.
\end{equation}
Indeed $\sum_{n\in\cI}n|f(n)|^2\le2N'N\|f\|_2^2$.
We need $W\ls (QP)^2/Z$.

Let $t,v$ denote the indices on the conjugate side.
The equality $su=tv$ contributes $\ls NQP$ by the
divisor bound. Otherwise $n$ divides the nonzero
integer $su-tv$, giving $\ls1$ choices per quadruple.
We can thus discard $u=v$ and $(st,uv)>1$ at cost
$\ls Q^2P$. Pairs with $(s,t)>Z$ cost $\ls (QP)^2/Z$
by summing over common divisors. These estimates suffice
since $J/P\le Z^{-1}$.

\subsect{The two phases}
Write $s=s_0a$, $t=t_0b$, putting the full powers of
all common primes in $s_0,t_0$. Thus
\[
  \rad(s_0)=\rad(t_0),\qquad (ab,s_0t_0)=(a,b)=1.
\]
Here $\rad$ is the product of the distinct prime factors.
Put $g=(s_0,t_0)$, $e_1=s_0/g$, $e_2=t_0/g$ and
$w=[s_0,t_0]$, with brackets denoting the least common
multiple. We have $s_0,t_0\le Z^2$ by $g\le Z$ and the
restriction on the powerful parts. Since $(n,g)=1$,
we can write
\begin{equation}\label{eq:difference}
                e_1 a u-e_2 b v=r n,\qquad 0<|r|\ll P.
\end{equation}
The size bound follows from $n\ge Q$. The two terms
on the left are coprime, so $(rn,abuv)=1$. We also
require $(n,w)=1$. The product of phases equals
\begin{equation}\label{eq:crt}
 \e_a\left(\frac{-b_s r}{s_0 e_2 b v}\right)
 \e_b\left(\frac{-b_t r}{t_0 e_1 a u}\right)
 \e_{s_0}\left(\frac{b_s}{a n}\right)
 \e_{t_0}\left(\frac{-b_t}{b n}\right)
\end{equation}
by the Chinese remainder theorem. For example
$n^{-1}\equiv-r/(e_2 b v)\bmod a$. Use one for a
phase of modulus one.

Fix $s_0,t_0,u,a$ and let $b\sim B=Q/t_0$ vary. For
each admissible $b$ consider the polynomial
\begin{align}
  T_b(\alpha,z)=\sum_{v,r} &D(n+ks)\ov{D(n+kt)}
      \e_a\left(\frac{-b_s r}{s_0 e_2 b v}\right) \notag\\
   &{}\cdot\e_{s_0}\left(\frac{b_s}{a n}\right)
                 \e(\alpha r)\e_{t_0}(z/n),
        \qquad \alpha\in\R/\Z,\quad z\bmod t_0 .       \label{eq:Tb}
\end{align}
The prime $v\sim P$ differs from $u$, $(uv,st)=1$,
and \eqref{eq:difference} defines an integer $n\in\cI$
coprime to $w$. In \eqref{eq:crt} the second and fourth
phases correspond to $\alpha$ given by
$(-b_t/(t_0 e_1 a u)\bmod b)/b$ and
$z=-b_t/b\bmod t_0$. Thus the contribution is bounded
using $\max_{\alpha,z}|T_b(\alpha,z)|$. This is where
we discard $\alpha_t$ and may extend the sum of maxima
to all $b\sim B$ coprime to $a w u$, dropping the
powerful part condition on $t$.

By Cauchy's inequality on the $O(P)$ coefficients of
$T_b^2$ and Parseval,
\[
   \max_{\alpha,z}|T_b(\alpha,z)|^4\ll P
      \sum_{z\bmod t_0}\int_0^1|T_b(\alpha,z)|^4\dd\alpha .
\]
We claim that for every $z$,
\begin{equation}\label{eq:fourth}
   \sum_{\substack{b\sim B\\(b,awu)=1}}\int_0^1|T_b(\alpha,z)|^4\dd\alpha
                 \ls BP^2 t_0 w s_0^\gamma .
\end{equation}
The proof of this estimate is the step that incorporates
the shifted weight into the amplification.

\subsect{Four copies}
Take $\epsilon_j=1,1,-1,-1$ successively and use
$(v_j,r_j)$ for the four pairs. Put
\[
      V=\prod_j v_j,\qquad F=\sum_j\epsilon_j r_j V/v_j .
\]
If $F=0$, a prime $v_j$ occurring only once would divide
$r_j$, which is impossible. There are $O(P^2)$ lists
of primes without such a prime. Once $b$ is fixed, each
$r_j$ has $\ls1$ choices by the divisor bound in
\eqref{eq:difference}. This gives $\ls BP^2$.

Now fix a list with $F\ne0$. Integration imposes
$\sum_j\epsilon_j r_j=0$, but the estimate below can
even include all lists after bounding each surviving
contribution in absolute value.
The phase of modulus $a$ becomes $\e_a(c/b)$ with
\[
      c\equiv -b_s F/(s_0 e_2 V)\bmod a,\qquad
                  (a,c)\le Z |F|\ll Z P^4 .
\]
For each $j$ the integrality of
$n_j=(e_1 a u-e_2 b v_j)/r_j$ imposes one residue
class of $b$ modulo $|r_j|$, since $(e_2 v_j,r_j)=1$
on every solution. Intersect the classes. If the
intersection is nonempty, it is one class modulo
$R=[|r_1|,\ldots,|r_4|]$. We have $(R,a)=1$ by
\eqref{eq:difference} and $R\ll P^4\le Q^{1/2}$.
Retain this progression in the phase of
Lemma~\ref{lem:phase}. Subdivide modulo $Rw$
into at most $w$ classes. These fix $b$ and all $n_j$
modulo $w$, hence all the small phases, $(b,w)=1$
and $(n_j,w)=1$. Conditions on the fixed data alone
can be imposed at the start. Use inclusion-exclusion for
$(b,uV)=1$ and keep $(b,a)=1$ in the reciprocal phase.
Within the retained progression, write each subclass
indicator modulo $Rw$ as an extra factor and expand
this factor by additive Fourier inversion. The cost
is one per subclass in the sum of absolute coefficients.
This applies also to the divisibility indicators for
$uV$. The total cost beyond the retained progression
is $\ls w$.

The interval conditions on $b,n_j,n_j+ks,n_j+kt$
cut out an interval in $b$, and all the real modulations
from \eqref{eq:block} give one real linear phase up to a
constant. The eight copies of the average in
\eqref{eq:block} have affine arguments in $b$ with slopes
\begin{equation}\label{eq:slopes}
               -e_2 v_j/r_j,\qquad -e_2 v_j/r_j+k t_0 .
\end{equation}
Both are nonzero. Vanishing of the second would give
$v_j=g k r_j$, impossible by $(v_j,r_j)=1$,
$(v_j,g)=1$ and $|k|<v_j$. These slopes are also
nonzero modulo the auxiliary prime $p_0$. The unreduced
numerators and denominators have size $O(Z^2 P(1+J))$
which is smaller than $p_0$ for large $Q$.

\subsect{Passing to the field}
All integer arguments of the $B_i$ in \eqref{eq:block}
lie within distance $8N$ of $\cI$ on the contributing
classes and intervals. This entire enlarged interval
embeds in $G$ even if its left endpoint is far from zero.
Extend each function from its image to $G$ by zero.
On the classes just found its arguments agree with
the affine expressions evaluated in $G$, using the
fractions \eqref{eq:slopes} there. We make this
replacement before expanding the class indicators.
No identification with integer values away from the
classes is required.

We can now use \eqref{eq:direction} with eight independent
variables $l_j$, using conjugated functions when required.
The Fourier expansion of the extra congruences only changes
the real modulation in Lemma~\ref{lem:phase}. The change
to probability averages costs $p_0(p_0/Q)^8\ll_d QJ^9$.
The product of the primes $p\parallel a$ not dividing $c$
is at least $a/(s_2\cdot\gcd(a,c))\gg Q/(s_0 Z^2 P^4)$, since the
powerful part $s_2$ of $s$ is at most $Z$. The resulting
bound for one list is
\[
           \ls QJ^8 w R^{-1+3\gamma}(s_0 Z^2 P^4/Q)^\gamma.
\]
There are $O(P^4)$ lists of primes $v_j$. For the four
nonzero $r_j$ the sum of $R^{-1+3\gamma}$ is
\[
       \ll \sum_{R\ll P^4}\tau(R)^4 R^{-1+3\gamma}
                                  \ls P^{12\gamma},
\]
since every $|r_j|$ divides $R$. Hence the terms with
$F\ne0$ together contribute
\[
    \ls QJ^8 w P^{4+12\gamma}(s_0 Z^2P^4/Q)^\gamma
                 \ll BP^2 t_0 w s_0^\gamma .
\]
Indeed $J^8 P^{2+12\gamma}(Z^2P^4/Q)^\gamma\le
Z^{1/2+8+66\gamma-(9+66\gamma)}\le1$.
This proves \eqref{eq:fourth}.

\subsect{Summing the common factors}
H\"older's inequality and \eqref{eq:fourth} bound the
sum over $b$ of the maxima by
\[
                  \ls B P^{3/4}(t_0^2 w s_0^\gamma)^{1/4}.
\]
There are $O(Q/s_0)$ choices of $a$ and $O(P)$ of $u$.
The remaining sum
\[
    \sum_{\rad(l)=\rad(m)}
        \frac{(m^2[l,m]\,l^\gamma)^{1/4}}{lm}
\]
converges. For $l=p^i,m=p^j$, $i,j\ge1$, the largest
summand occurs at $i=j=1$ and equals $p^{-5/4+\gamma/4}$.
Each further increase of either exponent gives a
geometric decrease with ratio at most $p^{-1/4}$.
This proves convergence by the Euler product.
The resulting bound $W\ls Q^2 P^{7/4}$ gives the
required factor $P^{-1/4}=Z^{-1}$ in \eqref{eq:first}.
Theorem~\ref{th:shift} follows.

\section{Progression sums and two measures}\label{sec:array}

From now on take \eqref{eq:sizes} and $\cI$ as in
Theorem~\ref{th:general}. We can suppose $Q$ is large
in terms of $s$. We give the spectral estimate underlying
that theorem. We use $P$ again, now for restriction
to a subset of $\cI$.

\subsect{Operators}
Fix one unit $a_q$ modulo each $q\sim Q$. For an array
$V$ with entries $V_q(y)$ for $y\bmod q$, use
\[
  \E_0 V=\frac1{Q^2}\sum_{q\sim Q}\sum_{y\bmod q}V_q(y),
  \qquad
  \E_\nu V=\frac1{QM}\sum_{q\sim Q}
       \sum_{\substack{m\sim M\\(m,q)=1}}V_q(a_q/m).
\]
Write $\E_q b_q=Q^{-1}\sum_{q\sim Q}b_q$. A row is
read periodically at integers. All these measures
have bounded mass. Write $\|\cdot\|_p$ on arrays for
the norm using $\E_0$ unless another measure is indicated.
On sequences use $\E_{\cI}$ as before. Inner products
are linear in the first variable. In particular
\begin{equation}\label{eq:U}
 U_q f(y)=\frac1J\sum_{\substack{n\in\cI\\n\equiv y\bmod q}} f(n),
 \qquad (U^* V)(n)=\E_q V_q(n)
\end{equation}
are adjoints since $N=QJ$.

Put $M_0=\#\{m\sim M\}$. Define
\begin{align*}
 \mu_q(y)&= H\sum_{\substack{m\sim M\\(m,q)=1}}\ind_{y=a_q/m},
 &
 d_{0,q}(y)&=\frac{H M_0}{q}\ind_{(y,q)=1},\\
 \delta&=\mu-d_0, &\sigma&=\mu+d_0 .
\end{align*}
Then $\E_\nu V=\E_0\mu V$. Since $M\le Q<q$ the
selected entries on a row are distinct, so $0\le\mu\le H$.
The density $d_0\ll1$ is the constant Fourier term in
the count of $m$ in $a_q/y\bmod q$ for a unit $y$.
The mass of $\sigma$ is bounded, and $\sigma\ll H$.

Let $\Pi_q$ be the orthogonal projection on the span
of Dirichlet characters of conductor at most $J$
on the units, using uniform probability there.
Restrict the input to the units and extend the result
by zero. Write $1_\times$ for restriction to the
units followed by zero extension. Put
\[
     \Omega=\Pi U,\qquad T=(1_\times-\Pi)U,\qquad K=U^*\delta U.
\]
At a unit $y=a_q/m$, character orthogonality gives
\begin{equation}\label{eq:pick}
        T_q f(a_q/m)=\frac1J\sum_{n\in\cI}f(n)
                                      \Delta_{q,J}(mn;a_q).
\end{equation}
The right side vanishes when $(m,q)>1$.

We use densities inside operators for multiplication.
For the set and restriction
\[
     \cG=\{n\in\cI:\ |U^*(\delta)(n)|\le 1\},\qquad
                        P f=\ind_{\cG} f
\]
we have $U^*(\sigma)\ll1$ on $\cG$ since
$\sigma=\delta+2d_0$. Here $U^*(\delta)$ is the
image of the array itself.

\begin{thm}\label{th:op}
Under the assumptions of Theorem~\ref{th:general},
uniformly in the units chosen, we have
\begin{equation}\label{eq:op}
 \E_{\cI}\ind_{\cG^c}\ls J^{-5s},\qquad
 \|P K P\|_{2\to2}\ls L,\qquad
             \E_0\sigma |T P f|^2\ls L\|f\|_2^2
\end{equation}
for every complex sequence $f$ on $\cI$.
The complement is taken in the integers of $\cI$.
\end{thm}

For this operator estimate one should expect an
exceptional set. For instance, for a given $n_0\in\cI$
coprime to many $q$ we can choose $a_q$ to sample its
class for every such $q$ having a unit in $(M,2M]$.
The diagonal of $K$ at $n_0$ is $U^*(\delta)(n_0)/J$,
which can then be large. For bounded sequences we can
afford to remove the entire exceptional set.

\subsect{The large sieve}
Although our projection uses multiplicative characters,
the required estimate follows from the additive large
sieve, as in \cite[Sections~4 and~12]{Pouly2026Sampling}.
Write $\widehat f(\alpha)=\sum_{n\in\cI} f(n)\e(-\alpha n)$.
On the units, every additive mode of denominator
$d\mid q$ factors through the units modulo $d$, so it
is a combination of Dirichlet characters of conductor
dividing $d$. Thus the best approximation property
of $\Pi_q$ gives, by Parseval on the full rows,
\begin{equation}\label{eq:LS}
  \|Tf\|_2^2\le
   \frac1{Q^2 J^2}\sum_{q\sim Q}\frac1q
     \sum_{\substack{d\mid q\\d>J}}\ \sum_{h\bmod d}^*
                          |\widehat f(h/d)|^2
           \ls J^{-1}\|f\|_2^2 .
\end{equation}
Indeed, for $d\sim R$ the reduced fractions are separated
by at least $1/(4R^2)$ modulo one, and summing $1/q$ over
multiples of $d$ costs $O(1/R)$. The additive large
sieve \cite{MV} bounds this part by
$O((N+R^2)/(NR))\|f\|_2^2$, which is $O(\|f\|_2^2/J)$
for $J\le R\le 2Q$. Sum over dyadic ranges.

\subsect{The projection kernel}
We will use
\begin{equation}\label{eq:inf}
  \|\Pi V\|_\infty\ls\|V\|_\infty,\qquad
  \|P T^*(\sigma V)\|_\infty\ls\|V\|_\infty .
\end{equation}
The projection is also self-adjoint for the counting
measure on the full row. On units $y,z$ its kernel
is
\begin{equation}\label{eq:Omega}
 \frac1{\vp(q)}\sum_{\substack{d\mid q\\d\le J}}
      \sum_{\chi^*\bmod d}^{\rm prim}\chi^*(y)\ov{\chi^*(z)}
  =\frac1{\vp(q)}\sum_{\substack{d\mid q\\d\le J}}
      \sum_{l\mid d}\mu_{\rm M}(d/l)\vp(l)\ind_{y\equiv z\bmod l}
\end{equation}
where $\mu_{\rm M}$ is the M\"obius function.
Indeed summing over primitive conductors dividing $l$
gives all the characters modulo $l$, so the formula
follows by M\"obius inversion. The kernel is zero off
the units. Summing its absolute value in $z$ costs
at most $\sum_{d\mid q}\tau(d)\ls1$, by counting the
$\vp(q)/\vp(l)$ lifts of a unit. This proves the first
bound of \eqref{eq:inf}.

For the second, the part with $U^*$ follows from
$P U^*(\sigma)\ll1$. For $\Omega^*=U^*\Pi$ and the
density $d_0$ use the first bound. For the density
$\mu$ each term indexed by $l\mid d$ in
\eqref{eq:Omega} costs at most
\[
     \frac{H\vp(l)}{\vp(q)}
       \sum_{\substack{m\sim M\\(m,q)=1}}\ind_{a_q/m\equiv y\bmod l}
          \le\frac{H\vp(l)}{\vp(q)}(M/l+1)\ls1 ,
\]
since $l\le J\le M$. Summing over the divisors gives
\eqref{eq:inf}.

Finally, uniformly at every $n\in\cI$,
\begin{equation}\label{eq:point}
       \E_q\frac1J
         \sum_{\substack{l\in\cI,\ l\ne n\\ l\equiv n\bmod q}}
            |f(l)|\ls\|f\|_1 .
\end{equation}
Each $l$ occurs for at most $\tau(|l-n|)\ls1$ moduli.
This observation will also bound the terms of a moment
with at least two distinct repeated indices.

\section{Testing the difference of the two measures}\label{sec:comparison}

Take in Theorem~\ref{th:shift}
\[
       d=2s-1,\qquad \gamma=2^{1-2s},\qquad
       Z=Q^{\gamma/(9+66\gamma)},\qquad E_*=\sqrt{N'/N}\,Z^{-1/2}.
\]
Then \eqref{eq:sizes} gives
\begin{equation}\label{eq:room}
      Z\ge J^{8s},\qquad N'\le Q J^s\le Q\sqrt Z,
          \qquad E_*\le J^{-(7s+1)/2}.
\end{equation}
In particular $J\le Z^{1/16}$. We use $D$ throughout
this section for a function of the form \eqref{eq:block}.

\begin{lem}\label{lem:test}
For any complex sequence $f$ we have
\begin{align}
  |\ia{K f}{D}|&\ls H E_*\|f\|_2,                              \label{eq:test}\\
  |\E_0 w(q)\delta_q(y) U_q f(y)|&\ls H E_*\|f\|_2
                                      \qquad(|w|\le1).          \label{eq:testzero}
\end{align}
In particular $\|U^*(\delta)\|_2\ls H E_*$.
\end{lem}

\begin{proof}
For a unit $n\bmod q$, $\mu_q(n)$ counts $m\sim M$
in $a_q/n\bmod q$ with weight $H$. Fourier inversion
gives
\[
  \delta_q(n)=\ind_{(n,q)=1}
        \sum_{0<|l|\le q/2} c_{q,l}\e_q(la_q/n),\qquad
  c_{q,l}=\frac Hq\sum_{m\sim M}\e_q(-lm),
\]
using just one of the endpoints for even $q$ and
reading the expression as zero off the units. We have
$|c_{q,l}|\ll H/|l|$. The part with $(l,q)>Z$ has
sum of absolute coefficients
\[
             \ll H\log(2q)\sum_{\substack{g\mid q\\g>Z}}g^{-1}
                  \ls H/Z .
\]
For each remaining $l$, take $b_q=la_q$ on the contributing
moduli and use zero coefficient and $b_q=1$ elsewhere.
Theorem~\ref{th:shift} and summation of $1/|l|$ give
\begin{equation}\label{eq:diag}
  \abs{\E_q\E_{\cI} w(q)\delta_q(n)
            f(n)\ov{D(n+kq)}}\ls H E_*\|f\|_2
\end{equation}
for each $|k|\le 3J$. The discarded frequencies are
admissible by Cauchy's inequality on $f$. Conjugation
preserves the form of a block.

For \eqref{eq:testzero} use $k=0$ and the constant
block on $\cI$, dividing by $\#\{l\sim Q\}/Q\asymp1$.
This also gives the last assertion by duality.
For \eqref{eq:test}, the expression
$\E_0\delta(U f)\ov{U D}$ opens as
\[
       \frac1J\sum_{|k|\le J}\E_q\E_{\cI}
                  \delta_q(n) f(n)\ov{D(n+kq)} .
\]
Indeed the second index in the class of $n$ differs
from it by such a multiple of $q$, and the extension
by zero enforces its interval. Apply \eqref{eq:diag}.
\end{proof}

In particular Chebyshev's inequality gives the first
estimate in \eqref{eq:op}, since
\begin{equation}\label{eq:bad}
        \E_{\cI}\ind_{\cG^c}\ls H^2 E_*^2\le J^{-5s}.
\end{equation}

\begin{lem}\label{lem:projection}
We have
\begin{align}
   \|\Omega^*\delta U f\|_\infty &\ls J^2 H E_*\|f\|_2,
                                                             \label{eq:adj}\\
   \|T^*\delta T-K\|_{2\to2}&\ls J^2 H E_*+J^6/M .              \label{eq:error}
\end{align}
\end{lem}

\begin{proof}
For \eqref{eq:adj} use the first kernel in
\eqref{eq:Omega} to evaluate $U^*\Pi(\delta U f)$ at
an integer $n$. For a fixed $d\le J$ and a primitive
character $\chi^*\bmod d$, the contribution is
\[
  \E_0 w(q)\delta_q(y) U_q(f\,\ov{\chi^*})(y),
  \qquad
  w(q)=\ind_{d\mid q}\ind_{(n,q)=1}\frac Q{\vp(q)}\chi^*(n) .
\]
Indeed $\chi^*$ is constant on each class modulo a
multiple of $d$, and $\delta$ is supported on the units.
The weight has modulus $\ls 1$. Apply
\eqref{eq:testzero} and sum over at most $O(J^2)$
characters. This proves \eqref{eq:adj}. The mixed forms
are therefore bounded by duality.

It remains to compare a product of two projections.
On an active row a product of two characters with one
conjugated is a function on the units modulo the least
common multiple $l$ of the conductors, where $l\mid q$
and $l\le J^2$. For any function $F$ of modulus at most
one on these units,
\begin{equation}\label{eq:row}
       \frac1M\sum_{\substack{m\sim M\\(m,q)=1}}F(a_q/m)
       =\frac{M_0}{Mq}\sum_{y\bmod q}^*F(y)
                         +O(l\tau(q)/M).
\end{equation}
Impose
coprimality to $l$ and use inclusion-exclusion over
the primes dividing $q$ but not $l$. For each divisor
$u$ so obtained put $m=um'$ and complete the sum
in periods of length $l$, with error $O(l)$ before
normalization. Inversion and multiplication by the
unit $a_q/u$ permute the units modulo $l$. The densities
combine to give the average over the units modulo $q$
with denominator $q$. Replacing $M$ by $M_0$ in its
multiplier costs $O(1/M)$.
This establishes \eqref{eq:row}. There are $O(J^2)$ terms in
$\Pi_q U_q f$ with coefficients of modulus at most
\[
    \frac1{J\vp(q)}\sum_{n\in\cI}|f(n)|\ls\|f\|_2 .
\]
Multiplying the error in \eqref{eq:row} by the two sums
of absolute coefficients and averaging over $q$ therefore
costs $\ls (J^6/M)\|f\|_2\|g\|_2$. Together with the
mixed forms this proves \eqref{eq:error}.
\end{proof}

\section{A large eigenvalue forces two large moments}\label{sec:spectrum}

We now exploit the comparison with only one input of
the special form \eqref{eq:block}. Put
\[
             \lambda=\|P K P\|_{2\to2}.
\]
The remaining claims of Theorem~\ref{th:op} will follow
from $\lambda\ls L$. Indeed, using $\sigma=\delta+2d_0$,
\eqref{eq:LS} and Lemma~\ref{lem:projection}, we have
\begin{equation}\label{eq:opT}
   \|P T^*\sigma T P\|_{2\to2}
       \ls \lambda+J^{-1}+J^2 H E_*+J^6/M
       \ll \lambda+J^{-1}.
\end{equation}
We used $M\ge J^{C_s-s}$, and $L\ge J^{-1}$.

Suppose henceforth that $\lambda\ge 2L$.
Take an eigenvector $h$ of the Hermitian operator
$P K P$ with eigenvalue $\lambda'$ of absolute value
$\lambda$. Use the normalization
\[
                  \|h\|_{2s}=1,\qquad x=\|h\|_2 .
\]
Then $0<x\ll1$, $P h=h$, and
\begin{equation}\label{eq:eigen}
                   \lambda' h=P U^*(\delta U h).
\end{equation}
Our moment is
\[
                     V=\E_0\sigma |U h|^{2s}.
\]

\begin{lem}\label{lem:force}
Under these assumptions,
\begin{equation}\label{eq:force}
                \lambda^s x^{2s}\ll_s V,\qquad
                \lambda^{2s-1}\ls V.
\end{equation}
\end{lem}
\begin{proof}
Taking the inner product in \eqref{eq:eigen} with $h$
gives $\lambda x^2\le\E_0\sigma |U h|^2$. The measure
has bounded mass, proving the first bound by H\"older.

For the other bound, consider
\[
         V_0\longmapsto P T^*(\sigma V_0)
\]
from the array with integral $\E_0\sigma$ to the integers
with measure $\E_{\cI}$. We omit entries of zero mass.
The adjoint is $T P$. By \eqref{eq:opT} the norm at
exponent two is $\ls\sqrt\lambda$, and by
\eqref{eq:inf} the norm at infinity is $\ls1$. Thus
Riesz--Thorin interpolation gives
\[
    \|P T^*(\sigma V_0)\|_{2s}
               \ls \lambda^{1/(2s)}(\E_0\sigma |V_0|^{2s})^{1/(2s)} .
\]
One can also see the power of $\lambda$ directly.
Write $A_2,A_\infty$ for the two operator norms just
bounded. The input of size at most $u/(2A_\infty)$
has output bounded by $u/2$. By Chebyshev's inequality
the measure of the output above $u$ in modulus is at most
\[
  \frac{4A_2^2}{u^2}\E_0\sigma |V_0|^2
                         \ind_{|V_0|>u/(2A_\infty)}.
\]
Integrate against $2s u^{2s-1}\dd u$ to obtain a factor
$O_s(A_2^2 A_\infty^{2s-2})$ on the $2s$-th moment.

Take $V_0=(\delta/\sigma)U h$ on the entries of positive
mass. The error in replacing $T^*$ here by $U^*$ is
$\ls J^2 H E_* x$ in supremum norm by \eqref{eq:adj}.
Consequently
\[
       \lambda\ls \lambda^{1/(2s)} V^{1/(2s)}
                     +J^2 H E_* x .
\]
For absorption, use \eqref{eq:adj} with a fixed
$\eps$ so small that $Q^\eps J^3 H E_*=o(1)$.
This is possible since $Z=Q^{\gamma/(9+66\gamma)}$,
$J\le Z^{1/(8s)}$ and $N'/N\le J^{s-1}$.
Thus the second term with this loss is $o(J^{-1})$.
The interpolation bound still has an arbitrary
$Q^\eps$ loss. Using $\lambda\ge2/J$ proves the
second assertion of \eqref{eq:force}.
\end{proof}

Keeping the power $\lambda^{1/(2s)}$ in the interpolation
is useful. The two lower bounds in \eqref{eq:force}
have different dependence on $x$. We shall match the
power of $x$ in the upper bound by taking their geometric
mean with suitable weights.

\begin{lem}\label{lem:against}
We have
\begin{align}
      \|h\|_\infty&\ls H^{1/(2s)}/\lambda,                      \label{eq:hmax}\\
      |\ia{h}{D}|&\ls \lambda^{-1}H E_* x                      \label{eq:hblock}
\end{align}
for all the functions $D$ in \eqref{eq:block} with
$d=2s-1$.
\end{lem}

\begin{proof}
On $\cG$, the term in \eqref{eq:eigen} at the very
integer $n$ where the equation is read is
$U^*(\delta)(n) h(n)/J$, of modulus at most
$|h(n)|/J$. Move it to the left, retaining a coefficient
of modulus at least $\lambda/2$. In the other terms
the total absolute mass is bounded by
$(1+1/J)U^*(\sigma)(n)\ll1$ since a class contains at
most $1+J$ integers. By H\"older, $\sigma\ll H$ and
\eqref{eq:point},
\[
  \lambda^{2s}|h(n)|^{2s}
       \ll_s H \E_q\frac1J
            \sum_{\substack{l\in\cI,\ l\ne n\\l\equiv n\bmod q}}
                         |h(l)|^{2s}
       \ls H .
\]
This proves \eqref{eq:hmax}, as $h$ vanishes off $\cG$.

On $\cG^c$ the term with $l=n$ vanishes instead.
By \eqref{eq:point}, $|K h(n)|\ls H x$ there.
The functions $D$ are bounded by two. It follows
from \eqref{eq:eigen}, \eqref{eq:test} and \eqref{eq:bad}
that
\[
  \lambda|\ia{h}{D}|
    \le |\ia{K h}{D}|+|\ia{(1-P)K h}{D}|
    \ls (H E_*+H^3 E_*^2)x
    \ll H E_* x .
\]
This proves \eqref{eq:hblock}.
\end{proof}

\section{Removing singletons in the full moment}\label{sec:moment}

Return to the full array and open
\begin{equation}\label{eq:opening}
 \E_0 |Uh|^{2s}=\frac1{Q^2J^{2s}}\sum_{q\sim Q}
       \sum_{\substack{n_1,\ldots,n_{2s}\in\cI\\
                n_1\equiv\cdots\equiv n_{2s}\bmod q}}
         h(n_1)\cdots h(n_s)\ov{h(n_{s+1})\cdots h(n_{2s})}.
\end{equation}
We will prove
\begin{equation}\label{eq:upper}
    V\ls L^{2s-1}+HJ^{-s} x^{2s/(s-1)} .
\end{equation}

\subsect{An index occurring once}
Partition the lists by their exact pattern of equality.
For a pattern with a singleton take the first singleton
as origin $n$. Write the other entries as $n+c_i q$
with $0<|c_i|\le J$. The equality conditions among
these other entries constrain just the integers $c_i$.
There are $O_s(J^{2s-1})$ choices. Fix one of them.
The joint sum in $n,q$ is then, up to conjugation
and the normalization,
an inner product of $h$ with a function of the form
\eqref{eq:block}, times $\|h\|_\infty^{2s-1}$. Indeed
each shifted function is $h/\|h\|_\infty$ or its
conjugate, and zero extension enforces the intervals.
The average over $q$ is precisely the average in the
block. The normalization from \eqref{eq:opening} is
$NQ/(Q^2 J^{2s})=J^{1-2s}$.

Thus Lemma~\ref{lem:against} bounds the entire
contribution of these patterns by
\[
  \ls E_* x H^{2-1/(2s)}\lambda^{-2s}.
\]
After multiplication by $H$ this is $\ls L^{2s-1}$.
Indeed $\lambda\ge L$, and
\[
       H^{3-1/(2s)}L^{1-4s}\le J^{7s/2}.
\]
The left side is a monomial in $H$ for fixed $J$.
At $H=1$ the exponent of $J$ is $s(4s-1)/(2s-2)\le7s/2$,
and at $H=J^s$ it is $3s-1/2$. Apply \eqref{eq:room}.

\subsect{All indices repeated}
A list with just one distinct entry contributes, after
summation in \eqref{eq:opening}, $O(J^{1-2s})$ by
$\|h\|_{2s}=1$. Every other remaining pattern has
$j$ distinct entries, $2\le j\le s$. Select two of them
$n,m$ with largest and second largest values of $|h|$,
breaking ties in order of appearance. The product in
absolute value is at most
\[
                       |h(n)|^{2s-2}|h(m)|^2
\]
since $m$ occurs at least twice. For fixed $n\ne m$,
$q$ divides their difference. For each of the
$\ls1$ possible moduli, the other $j-2$ entries can be
chosen in $O_s(J^{j-2})$ ways. Summing over the
boundedly many choices of positions and patterns gives
\[
   \ls \frac{J^{s-2} N^2}{Q^2 J^{2s}}
                   \|h\|_{2s-2}^{2s-2}\|h\|_2^2
     \le J^{-s}x^{2s/(s-1)} .
\]
Indeed H\"older applied to $|h|^{2s-2}$ gives
$\|h\|_{2s-2}^{2s-2}\le x^{2/(s-1)}$.
Since $\sigma\ll H$ and $H J^{1-2s}\le L^{2s-1}$
by $J^{1-s}\le J^{-1}\le L$, the estimates on the
full array give \eqref{eq:upper}. We use positivity to pass to the
sample only after treating all the terms together.

\begin{proof}[Proof of Theorem~\ref{th:op}]
If the first term in \eqref{eq:upper} is at least the
second, \eqref{eq:force} gives
\[
       \lambda^{2s-1}\ls L^{2s-1}.
\]
Otherwise take the
geometric mean of \eqref{eq:force} with weights
$1/(s-1)$ and $1-1/(s-1)$ respectively. This gives
\[
   \lambda^{2s-2} x^{2s/(s-1)}
          \ls V\ls H J^{-s} x^{2s/(s-1)} .
\]
Cancelling the common positive power of $x$ gives
$\lambda\ls L$ in this case as well. This completes
the argument by \eqref{eq:opT} and \eqref{eq:bad}.
\end{proof}

\section{The diagonal and the interval cutoffs}\label{sec:completion}

\begin{proof}[Proof of Theorem~\ref{th:diag}]
The diagonal of $K$ is multiplication by $U^*(\delta)/J$.
Let $K^\circ$ denote $K$ with this diagonal removed.
We claim that
\begin{equation}\label{eq:deleted}
                       \|K^\circ\|_{2\to2}\ls L .
\end{equation}
On $\cG$ the diagonal has modulus at most $1/J$, so
Theorem~\ref{th:op} gives the claim for $P K^\circ P$.
On all of $\cI$, \eqref{eq:point} gives
$\|K^\circ f\|_\infty\ls H\|f\|_2$.
Consequently
\[
        \|(1-P)K^\circ\|_{2\to2}
              \ls H (\E_{\cI}\ind_{\cG^c})^{1/2}
              \ls H^2 E_*\le J^{-1}.
\]
Use the adjoint to bound $P K^\circ(1-P)$ as well.
This proves \eqref{eq:deleted}.

Now $\mu=\delta+d_0$. By \eqref{eq:LS},
$\|T^*d_0 T\|_{2\to2}\ls J^{-1}$.
Equation~\eqref{eq:error} replaces $T^*\delta T$ by
$K$ within the same bound, and \eqref{eq:deleted}
removes all of $K$ except its diagonal with error
$\ls L$. We can replace $U^*(\delta)/J$ there by
$U^*(\mu)/J$ since $U^*(d_0)\ll1$. Thus
\[
        \E_\nu |T f|^2
             = J^{-1}\E_\nu U|f|^2 + O_{s,\eps}(Q^\eps L\|f\|_2^2).
\]
Using \eqref{eq:pick} and \eqref{eq:U} gives
\eqref{eq:diagonal}.
\end{proof}

For $|A|\le1$, we have $U|A|^2\le 1+1/J$ and
$L\ge1/J$. Hence \eqref{eq:general} follows for the
full interval by taking the maximizing $a_q$ separately
for each row in Theorem~\ref{th:diag}.

\subsect{Completion on the short side}
Let $\mathcal X$ be any set of characters modulo $q$
with conductors at most $J$. For complex $b_\chi$,
\begin{align}
  \frac1M\sum_{\substack{m\sim M\\(m,q)=1}}
        \abs{\sum_{\chi\in\mathcal X} b_\chi\chi(a_q/m)}^2
  &=\frac{\vp(q)}q\sum_{\chi\in\mathcal X}|b_\chi|^2
      +O\left(\frac{J^2\tau(q)}M
                 \left(\sum_{\chi\in\mathcal X}|b_\chi|\right)^2\right).
                                                        \label{eq:short}
\end{align}
The same holds for $\chi(m)$. For a pair of characters
apply \eqref{eq:row} to their product with one conjugated
on the units modulo the least common multiple of the
conductors. Use orthogonality and absorb the error
from $|M_0/M-1|\le1/M$. For $\chi(m)$ omit the
permutation by inversion. This gives \eqref{eq:short},
which we need in Section~\ref{sec:primes}.

\subsect{Inserting cutoffs}
Use the following observation also for the conductor
corrections below. For $R=\lceil 4N\rceil$ the indicator
of any subinterval $I$ of $\cI$ on the integers in
$\cI$ can be written
\[
          \ind_I(n)=\sum_{|k|\le R/2} c_{k,I}\e(kn/R),
                   \qquad |c_{k,I}|\ll(1+|k|)^{-1},
\]
using just one representative of each frequency.
Indeed the integers of $I$ form an arc modulo $R$,
and the geometric sum gives the bound.
Use the triangle inequality before taking the interval
supremum. The norm in \eqref{eq:general}, with the
outer square root taken, is then bounded by a constant
times the sum of the corresponding full interval
norms for $A(n)\e(kn/R)$ weighted by $(1+|k|)^{-1}$.
This follows by the triangle inequality in the successive
second norms and maxima. It works for any kernel
independent of $A$ in place of $\Delta_{q,J}(mn;a)/J$.
It costs a logarithm for a uniform bound, which finishes
Theorem~\ref{th:general}. No Siegel--Walfisz condition
is used on the twisted sequences.

\section{Distribution up to the stated level}\label{sec:primes}

We prove Corollary~\ref{cor:bilinear} and
Theorem~\ref{th:primes}. The proof follows the reduction
of conductors and lifting of moduli in
\cite[Sections~13 and~14]{Pouly2026Sampling}.
We keep one cutoff in the conductors when comparing
different moduli. Take $\cI=(N,2N]$,
$\ell_N=\log(2N)$ and let
\[
  E_D(q)=\max_{a\bmod q}^*\frac1M\sum_{m\sim M}\sup_{I\subset\cI}
            \abs{\frac qN\sum_{n\in I} A(n)\Delta_{q,D}(mn;a)}^2.
\]

\subsect{Two intervals of large moduli}
Choose $\theta'>\theta$ in the same range \eqref{eq:range}
with $s,\beta$ fixed. The two inequalities there allow
a number $j$ with
\[
          \frac{\beta+\theta'}s<j<
        \min\left(\beta-\theta',\frac{1/2+\theta'}{C_s}\right).
\]
Put
\[
 Q_*=X^{1/2+\theta'},\qquad b=\lceil X^{\beta-\theta'-j}\rceil,
 \qquad N_0=N/b.
\]
Use either $Q=Q_*$ or $Q=2Q_*$. Then
\[
     J_0=N_0/Q\asymp X^j,\quad J_0^{C_s}\le Q,\quad
      1\le H=Q/M\le J_0^s N^{-\eta}
\]
for some fixed $\eta>0$ and all large $X$.
Also $b\le J_0^{s-1}$ since $\beta-\theta'<sj$.
On a piece of length $N_0$ with $N'=N$ write
$L_0=(H/J_0^s)^{1/(2s-2)}$ and take $E_*$ from
Section~\ref{sec:comparison} with these parameters.
Choose $c>0$ so small that
\begin{equation}\label{eq:roomc}
   X^{5c}\left(L_0+H E_*+J_0^6/M+X^{\theta-\theta'}\right)\le1
\end{equation}
for both $Q$. This is possible by \eqref{eq:room} and
$M\ge J_0^{C_s-s}$.

First suppose that $\|A\|_\infty\le X^{2c}$.
Keep the second moment conditions of \eqref{eq:div}.

Partition $\cI$ into $b$ consecutive intervals of
length $N_0$, open on the left. The normalized sum in
$E_{J_0}(q)$ is the average of the corresponding sums
on these pieces with the normalization $q/N_0$.
Bound its square in modulus by the mean of the squares.
On each piece use Theorem~\ref{th:general}, with
$N'=N$ and length $N_0$. We have $q/N_0\asymp1/J_0$
so the mean of $E_{J_0}(q)$ over $q\sim Q$ is
$\ll_{s,\eps} Q^\eps X^{4c}L_0$, saving a power of
$X$ by \eqref{eq:roomc}. The class and interval may
be optimized separately on each piece.
All further conductor corrections will be taken on the
original interval or its subintervals.

\subsect{A common cutoff}
Take $D=(\log N)^C$ with $C$ fixed, so $D<J_0$
for large $N$. We bound the correction for characters
$\mathcal X_q$ with $D<\cond(\chi)\le J_0$.
First omit the interval supremum and put
$S_q(\chi)=\sum_{n\in\cI}A(n)\chi(n)$.
After normalization the coefficient of $\chi(m)$ is
$q\ov{\chi(a)}S_q(\chi)/(N\vp(q))$, of modulus
$\ll \ell_N^{1+K/2}$ by Cauchy's inequality. Applying \eqref{eq:short} with
$J_0$ bounds the mean square in $m$ by
\begin{equation}\label{eq:corr}
         \frac q{N^2\vp(q)}
                   \sum_{\chi\in\mathcal X_q}|S_q(\chi)|^2
              +O_{\eps,K}(N^\eps J_0^6/M).
\end{equation}
This error saves a power by \eqref{eq:roomc} for
sufficiently small $\eps$.

A primitive character $\chi^*$ of conductor $l\mid q$
induces exactly one character modulo $q$. By
M\"obius inversion on the remaining coprimality with
$q/l$, then Cauchy's inequality with weights $1/u$,
\[
   |S_q(\chi)|^2\ll \ell_N\sum_{u\mid q/l} u
                \abs{\sum_{un\in\cI} A(un)\chi^*(n)}^2 .
\]
For $l\sim R$ there are $O(Q/(ul))$ moduli divisible
by $ul$. Using $q/\vp(q)\ll\ell_N$, the contribution
of these conductors to the mean of the main term in
\eqref{eq:corr} is
\begin{align*}
 &\ll \frac{\ell_N^2}{R N^2}
       \sum_{u\le2Q/R}\sum_{l\sim R}\sum_{\chi^*\bmod l}^{\rm prim}
              \abs{\sum_{un\in\cI} A(un)\chi^*(n)}^2\\
 &\ll \frac{\ell_N^2}{R N^2}
        \sum_{u\le2Q/R}(R^2+N/u)
                       \sum_{un\in\cI}|A(un)|^2\\
 &\ll \ell_N^{K+3}\left(R N^{-1/2}+\frac1R\right).
\end{align*}
Here we used the multiplicative large sieve for primitive
characters \cite[Chapter~7]{IK}. To obtain the last line
write $m=un$ and use $\tau(m)\ll\sqrt N$ and
$\sum_{u\mid m}1/u\ll\ell_N$ on $\cI$. The first term
is small enough since $R\le J_0\le N^{1/C_s}$.
This argument uses only the second moment of $A$.

Sum over dyadic ranges starting at $D$ and use the
interval argument of Section~\ref{sec:completion}, which
preserves the bounds on $A$. We obtain,
for each $B_1>0$, by taking $C=C(B_1,K)$ large enough,
\begin{equation}\label{eq:top}
            \sum_{Q_*<l\le4Q_*}E_D(l)\ll Q_*(\log X)^{-B_1}.
\end{equation}
The constants in the powers of $\ell_N$ above depend
only on $K$, so $C$ need not depend on $c$.

\subsect{Smaller moduli}
For $r,q\ge1$ and a unit $a\bmod q$ we have
\begin{equation}\label{eq:lift}
   \sum_{\substack{b\bmod qr,\ (b,qr)=1\\b\equiv a\bmod q}}
         \Delta_{qr,D}(l;b)=
                      \ind_{(l,r)=1}\Delta_{q,D}(l;a).
\end{equation}
This holds for the indicators. For the other terms
the reduction of unit groups is surjective, and a
character sums to zero over the lifts unless it factors
through the smaller unit group. In the latter case its
conductor is unchanged and the kernel has size
$\vp(qr)/\vp(q)$. Both sides vanish on nonunits
modulo $qr$. This proves \eqref{eq:lift} also when
$r$ and $q$ have a common factor.

Let $1/2\le Q'\le X^{1/2+\theta}$ and $R=Q_*/Q'$.
For $q\sim Q'$ choose a maximizing $a$ in $E_D(q)$.
For every prime $r\sim R$ we have $Q_*<qr\le4Q_*$.
By \eqref{eq:lift}, the part of the normalized sum
with $r\nmid mn$ is $1/r$ times the sum over at most
$r$ lifts of the sums normalized by $qr/N$.
By Cauchy's inequality, taking the interval supremum
and averaging the squares over $m$ gives at most
$E_D(qr)$ for this part. The lifts do not depend on $m$.

For the other part, the full sum with absolute values
on all terms satisfies
\[
        \frac qN\sum_{n\in\cI}|A(n)\Delta_{q,D}(mn;a)|
                              \ll_{C} X^{2c}\ell_N^{2C+1} .
\]
Indeed $q<N$, a progression has at most $1+N/q$
terms, and there are $O(D^2)$ characters. For the
square of the contribution with $r\mid mn$, use this
bound on one factor and keep $r\mid mn$ in the other.
There are $O_{\theta,\theta'}(1)$ primes $r\sim R$
dividing any given $mn$, since $R\ge X^{\theta'-\theta}$
and $mn\le4X$. Thus averaging over these primes gives
\[
    E_D(q)\ll \frac{\log(2R)}R
        \sum_{\substack{r\sim R\\r\ {\rm prime}}}E_D(qr)
                   + O_{\eps,C}(X^{4c+\eps}/R)
\]
by the prime number theorem, absorbing logarithms in
the arbitrary power. Every $qr$ has boundedly many
representations by the same count of prime factors.
Consequently \eqref{eq:top} gives
\[
      \frac1{Q'}\sum_{q\sim Q'} E_D(q)
           \ll(\log X)^{1-B_1}+O_{\eps,C}(X^{4c+\eps}/R).
\]
Take $0<\eps<c$ and use \eqref{eq:roomc}.
By Cauchy's inequality the summand of \eqref{eq:bilinear}
at $q$ is at most $(MN/q)(\log X)^{K/2} E_D(q)^{1/2}$.
Use Cauchy's inequality in $q$, sum over the dyadic
ranges down to $1$, and take $B_1>2B+K+4$. This proves
\eqref{eq:bilinear} when $\|A\|_\infty\le X^{2c}$.

\subsect{Large coefficients}
For the remaining case we have
$\|\xi_{q,a}\|_\infty\le X^c$ everywhere. Put
$g(n)=|A(n)|\ind_{|A(n)|>X^{2c}}$.
We have $\|g\|_1\le X^{-2c}(\log X)^K$ and
$\|g\|_2\le(\log X)^{K/2}$. Define the nonnegative sums
\[
  F(q)=\max_{a\bmod q}^*\frac q{MN}
          \sum_{\substack{m\sim M,\ n\sim N\\ mn\equiv a\bmod q}}g(n).
\]
We claim for $Q=Q_*,2Q_*$ that
\[
  \frac1Q\sum_{q\sim Q} F(q)
     \ll \|g\|_1+X^{-3c}\|g\|_2 .
\]
Choose the maximizing units. For one of the $b$ pieces
$\mathcal J$ let $g_\mathcal J$ denote the restriction,
with norms normalized by $N_0$. With $N_0$ in place of
$N$ in the denominator of $F(q)$, the contribution of
this piece to the average is at most
\[
  2\E_\nu U g_\mathcal J
   = 2\ia{g_\mathcal J}{U^*(d_0+\delta)}
   \ll \|g_\mathcal J\|_1 + X^{-3c}\|g_\mathcal J\|_2 .
\]
Indeed $q/Q\le2$, $U^*(d_0)\ll1$ and
Lemma~\ref{lem:test} gives $\|U^*(\delta)\|_2\ls H E_*$.
Use \eqref{eq:roomc}. Averaging these bounds over the
pieces proves the claim by Cauchy's inequality.

For $q\sim Q'$ as above, at least half the primes
$r\sim R$ are coprime to any given $mn$, for large $X$.
For such $r$ the pair in $F(q)$ belongs to one of at
most $r$ unit classes above $a$. By positivity this gives
\[
    F(q)\le \frac{2}{\#\{r\sim R:\ r\ {\rm prime}\}}
                 \sum_{\substack{r\sim R\\r\ {\rm prime}}} F(qr).
\]
The bounded multiplicity of $qr$ now gives
$\sum_{q\sim Q'} F(q)/Q'\ll X^{-2c}(\log X)^{K+1}$.
Thus in \eqref{eq:bilinear} the large terms cost at most a constant times
\[
   X^{1+c}\sum_{q\le X^{1/2+\theta}}
       \left(\frac{F(q)}q+\frac{D^2}{\vp(q)}\|g\|_1\right)
                 \ll_{K,C} X^{1-c}(\log X)^{K+2C+3}.
\]
This handles the interval maxima too, and proves
\eqref{eq:bilinear} for the full sequence.

\subsect{Removing small conductors}
If $A$ satisfies \eqref{eq:sw}, the correction from the
nonprincipal characters of conductor at most $D$ costs
at most
\[
     \ll X D^2(\log X)^{K/2-B'}
          \sum_{q\le X^{1/2+\theta}}\frac{\tau(q)^{K_1}}{\vp(q)}
\]
for every $B'>0$. This uses \eqref{eq:sw} with $r=q$
on the original sequence. The sum is bounded by a fixed
power of $\log X$. Indeed for integer $k\ge K_1$ we have
$\tau(q)^k\le\tau_{2^k}(q)$, by recording at each prime
power the sizes of the $2^k$ membership patterns of $k$
initial segments of the exponent positions. The sizes
recover all $k$ initial segment lengths. Sum the resulting
ordered divisor function with weight $1/q$ by harmonic
summation in each variable and use $q/\vp(q)\ll\log(2q)$.
Choosing $B'$ sufficiently large after $C$ proves the
last assertion of Corollary~\ref{cor:bilinear}.

For $A=\ind_{\bbP}$, the prime indicator,
\eqref{eq:sw} follows by the Siegel--Walfisz theorem
\cite[Corollary~5.29]{IK} and partial summation.
Coprimality to $r$ removes at most $O(\log(2N))$
primes. Take the short weights equal to one. Since
$q<N$, the discrepancy for $(m,q)=1$ is exactly the
one in \eqref{eq:prime}. This proves Theorem~\ref{th:primes}.

\section{A second moment in the long variable}\label{sec:dual}

\begin{proof}[Proof of Corollary~\ref{cor:dual}]
Test $B(n)$ against any $A$ with $\sum_{n\sim N}|A(n)|^2\le N$.
For the part with $\Delta_{q,D}$ in place of
$\Delta_{q,1}$ in $B(n)$ we have
\[
           \abs{\sum_{n\sim N}A(n) B_D(n)}
                  \ll X(\log X)^{-B_1}
\]
for any prescribed $B_1>0$, by taking $C$ large in
Corollary~\ref{cor:bilinear} and $D=(\log N)^C$.
Here $\xi_{q,a}=w_q$ and for each $q,m$ we use the
interval $n\le t_q/m$ within $(N,2N]$.

For a nonprincipal character of conductor at most $D$,
sum over $m$ first. At each $n$ and $q$ we have
\[
 \abs{\sum_{\substack{m\in I_q\\m\le t_q/n}}w_q(m)\chi(m)}
    \ll_{B',C} M(\log X)^{-B'}\tau(q)^{K_1}
\]
for every $B'>0$. This follows from \eqref{eq:sw} with
$r=q$ since $X^{1/2+\theta}<M^2$ by \eqref{eq:range}
and $\log X\asymp\log M$. We also have
$\sum_n |A(n)|\ll N$ on this interval. As at the end of
Section~\ref{sec:primes}, the contribution of the
$O(D^2)$ characters per modulus is therefore admissible.
We obtain the same bound for the pairing with $B$.
Taking $A$ proportional to $\ov B$ and $2B_1>A_0+1$
proves both assertions.
\end{proof}

\subsect{Rough cofactors}
Take $w(m)=1$ if no prime $p\le y$ divides $m$, and zero
otherwise. Here $y=\exp(\log X/(\log\log X)^2)$.
Put $k=\lfloor(\log\log X)^2/10\rfloor$ and let $P_y$
denote the product of those primes. By the alternating
binomial identity,
\[
  \abs{w(m)-\sum_{\substack{d\mid(m,P_y)\\\omega(d)<k}}\mu_{\rm M}(d)}
     \le\sum_{\substack{d\mid(m,P_y)\\\omega(d)=k}}1 .
\]
All these $d$ are at most $X^{1/10}$. By Mertens'
estimate for the primes the right side sums over
$m\sim M$ to at most
\[
     \frac{2M}{k!}\left(\sum_{p\le y}\frac1p\right)^k
                   \ll_B M(\log X)^{-B}
\]
for every fixed $B$. In the truncated sum impose $(m,r)=1$
by inclusion-exclusion. For each $d$ and each divisor
of $r$, the sum of a nonprincipal primitive character
on multiples of their least common multiple over an
interval is bounded by the conductor, by periodicity.
Hence this part of \eqref{eq:sw} is
$O(X^{1/10}\tau(r)(\log M)^C)$. This proves \eqref{eq:sw}.

In \cite[Sections~7--9]{CosmosEH} a long prime and a rough
cofactor occur in a sufficient condition for a distribution
estimate for the primes. In that notation our
\eqref{eq:dual} gives the requested logarithmic saving
in the square for the dyadic block of lengths $P=N$ and
$M$ satisfying \eqref{eq:range}, with $X=PM$ and
moduli up to $X^{1/2+\theta}$. No primes need be removed
from this square. The short interval may be restricted
further in each row. This does not cover the full range
required for the prime problem. In particular the
counterexamples to a uniform second moment with very
short cofactors in \cite[Section~9]{CosmosEH} lie outside
our range.

For the rough weight alone there is also a deduction from
\cite[Theorem~1.2]{Pouly2026NumeratorsVtwo}. Take instead
$k=\lfloor(\log\log X)^{3/2}\rfloor$, which still gives
arbitrary logarithmic savings in the binomial remainder.
Then $d\le y^k=X^{o(1)}$. In the pairing above put
$m=du$ and omit $q$ sharing a prime with $d$.
Apply the cited theorem at frequency zero with lengths
$M/d,N$, product $X/d$, class $a_q/d$ and the induced
cutoffs. Its size conditions hold with room since
$1/2-\beta>37/76$ and $69\theta+38\beta<1/2$ by
\eqref{eq:range}. This gives a power saving for the
truncated terms. For the remainder use the same bound
with $|A|$ for the uncentered count minus its mean.
Both the mean and the absolute centering term cost
$O(X(\log X)^2/d)$ per divisor, summable with the
required saving over $\omega(d)=k$, $d\mid P_y$.
The proof of Corollary~\ref{cor:dual} does not need
a divisor expansion for general $w_q$.

\subsect{Acknowledgement}
I thank Runbo Li for suggesting the question about balanced
bilinear sums in a fixed residue class beyond the square root
with no restriction on the factorization of the modulus,
and for emphasizing the case of products of primes.

\clearpage
\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with
the research, proofs, writing, literature search, programming
and internal reviews. No part is claimed to have been verified
and understood by a human. The supplementary files
\texttt{Stepwise.lean} and \texttt{stepwise\_checks.py} address
selected algebraic identities and finite examples. They do
not verify the analytic estimates or the full theorems.

\begingroup
\fontsize{10.2pt}{12.3pt}\selectfont

\endgroup

\end{document}